\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,float,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Five-column cyclic difference matrices at twelve orders of the form 9p},pdfauthor={Peiwei Wu and Qian Peng},pdflang={en}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\CSN}{\operatorname{CSN}}
\newcommand{\set}[1]{\{#1\}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title{Five-column cyclic difference matrices\\ at twelve orders of the form \(9p\)}
\author{Peiwei Wu and Qian Peng\thanks{Corresponding author.}\\[3pt]
  \small The University of Melbourne}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
We construct index-one five-column difference matrices over the cyclic groups of order \(9p\) for twelve primes \(p\). Combined with the existence theorem of Pan, Abel, Bunjamin, Feng, Tsang Ung and Wang, the constructions cover every odd order \(v\) with \(5\leq v<639\), except \(9\). At order \(333\), varying the labelling of the starter blocks gives more than \(10^{19}\) inequivalent matrices.
\end{abstract}

\section{Introduction}
An index-one difference matrix over a cyclic group \(C_v=\Z/v\Z\) has \(v\) rows. The entrywise difference of any two columns contains each element of \(C_v\) exactly once. We use five columns, so our matrices are the transposes of the five-row matrices in the design literature.

Pan et al.~\cite[Theorem~3(3)]{pan} proved existence for odd \(v\geq5\), apart from \(9\) and possible exceptions \(9p\) with \(p>31\) prime and \(p\ne109\). At these remaining orders, the covering-scheme bounds of Castoldi et al.~\cite[\S6]{castoldi} allow more than one occurrence of a difference. To attain the lower bound of \(9p\) rows, each pair of columns must cover every residue exactly once. This is the difference-matrix problem.

The first order left by Pan et al. is \(333=9\cdot37\). We give constructions at that order and eleven others from the list of Abel, Finizio, Ge and Greig~\cite[p.~1672]{abel}.

\begin{theorem}\label{thm:orders}
There is a five-column difference matrix of index one over \(C_{9p}\) for each
\[
p\in\set{37,41,43,47,53,59,61,67,73,79,97,103}.
\]
In particular, such a matrix exists for every odd \(v\) with \(5\leq v<639\) and \(v\ne9\).
\end{theorem}

The next order left by the theorem of Pan et al. and our constructions is \(639=9\cdot71\). Four of the twelve orders lie above this cutoff. The six starters at order \(333\) and the data for the other eleven orders were first archived in~\cite{release333,release11}, respectively. We give them a common proof and use the freedom to label the blocks at order \(333\) to count inequivalent matrices.

\begin{corollary}\label{cor:consequences}
At each of the twelve orders \(v\), the five-factor strength-two covering scheme number is \(\CSN(2,5,C_v)=v\), and \(C_v\) admits three pairwise orthogonal orthomorphisms.
\end{corollary}
\begin{proof}
In a strength-two covering scheme a pair of columns must exhibit every group difference at least once~\cite{castoldi}. A single row supplies only one difference to a fixed column pair. Thus at least \(v\) rows are necessary, and the difference matrix of Theorem~\ref{thm:orders} attains this bound.

Subtract the first entry of each row from every entry in that row. The first column becomes zero and the second is a permutation of \(C_v\), so we may index the rows by its entries \(x\). Write the last three columns as \(f_1(x),f_2(x),f_3(x)\). The differences with the first two columns imply that both \(f_i\) and \(f_i-\mathrm{id}\) are permutations, which makes \(f_i\) an orthomorphism. The remaining three column pairs say precisely that every \(f_i-f_j\), \(i\ne j\), is a permutation.
\end{proof}

\section{From starter blocks to five columns}
The construction reduces the matrix problem to a list of small blocks. On a block of prime-power size, affine maps supply each ordered pair of distinct points once in any two chosen positions. It therefore suffices to find blocks whose directed differences partition the nonzero residues, or all residues outside a subgroup that can be filled separately.

Suppose \(h\mid v\), put \(t=v/h\), and let \(H=tC_v\) be the subgroup of order \(h\). A block consists of distinct elements of \(C_v\). Each ordered pair of distinct entries \(x,y\) in a block contributes the directed difference \(y-x\). Our certificates give a family of blocks for which these differences, taken together, contain each element of \(C_v\setminus H\) exactly once and no element of \(H\). When \(h=1\), only the zero difference remains to be filled.

\begin{lemma}\label{lem:fill}
Suppose the blocks have the difference property above. If each block size is a prime power at least five, and \(h=1\) or \(h\) is prime with \(h\geq5\), then they yield a five-column difference matrix over \(C_v\).
\end{lemma}
\begin{proof}
For a block \(B\) of size \(q\), choose a bijection \(e:\F_q\to B\) and five distinct points \(s_0,\ldots,s_4\) of \(\F_q\). For each \(a\in\F_q^\times\) and \(b\in\F_q\), form the row
\[
\bigl(e(as_i+b)-e(as_0+b)\bigr)_{i=0}^4 .
\]
Fix \(i\ne j\). Given distinct \(x,y\in\F_q\), the equations \(as_i+b=x\) and \(as_j+b=y\) have exactly one solution, with \(a=(y-x)/(s_j-s_i)\ne0\). Thus this pair of columns contributes all directed differences in \(B\), once per ordered pair. Using all the blocks gives exactly the residues outside \(H\).

Append the \(h\) rows
\[
(0,tr,2tr,3tr,4tr),\qquad 0\leq r<h .
\]
For \(h=1\) this is the zero row. For \(h\) prime with \(h\geq5\), multiplication by \(j-i\) permutes the residues modulo \(h\), so the appended differences list \(H\) exactly once. Every column pair now contains each of the \(v\) residues once.
\end{proof}

The lemma specializes the filling construction of Pan et al.~\cite[Construction~4]{pan}. Mixed block sizes five and nine were used, for example, by Abel and Bennett~\cite[Lemma~7.1]{bennett} and in the construction at order 171 in~\cite[Lemma~7]{pan}. The inputs specific to Theorem~\ref{thm:orders} are the starter blocks.

To read Table~\ref{tab:orders}, multiply a starter \(B\) by the unit \(u\) entrywise. A starter marked fixed contributes one block, and any other contributes \(B,uB,\ldots,u^{d-1}B\). In the last column \(q^m\) means \(m\) developed blocks of size \(q\). The values of \(h\) show which of the two cases of Lemma~\ref{lem:fill} applies.

\begin{table}[H]
\centering\small
\caption{Data for the twelve cyclic groups. The last column counts blocks after multiplication by the indicated powers of \(u\).}\label{tab:orders}
\begin{tabular}{@{}rrrrrrl@{}}\toprule
\(v\)&\(p\)&\(u\)&\(d\)&\(h\)&Starters&Developed block sizes\\\midrule
333&37&10&3&1&6&\(5^{13},9^1\)\\
369&41&206&2&41&7&\(5^8,7^4\)\\
387&43&208&3&1&8&\(5^{13},7^3\)\\
423&47&377&2&47&9&\(5^{16},8^1\)\\
477&53&107&2&53&8&\(5^{10},7^4,8^1\)\\
531&59&296&2&59&11&\(5^{20},9^1\)\\
549&61&352&3&1&7&\(5^{13},9^4\)\\
603&67&37&3&1&12&\(5^{16},7^5,9^1\)\\
657&73&64&3&1&10&\(5^{16},8^6\)\\
711&79&55&3&1&9&\(5^{13},7^9,9^1\)\\
873&97&352&3&1&15&\(5^{40},9^1\)\\
927&103&46&3&1&13&\(5^{19},7^9,8^3\)\\
\bottomrule\end{tabular}
\end{table}

\subsection{A complete difference family at order 333}\label{sec:333}
At order \(333\) there is no subgroup left to fill except \(\{0\}\). We use multiplication by \(u=10\), with \(u^3=1\) in \(C_{333}\), to build the full family from six small blocks. In Table~\ref{tab:333}, \(A\) and \(B\) are fixed as sets by \(u\). Each of the other four starters contributes three blocks.
\begin{table}[H]
\centering\small
\caption{Six starters for \(C_{333}\).}\label{tab:333}
\begin{tabular}{@{}lll@{}}\toprule
Starter & Elements in \(C_{333}\) & Multipliers\\\midrule
\(A\)&\(0,37,111,112,121,211,237,39,57\)&\(1\)\\
\(B\)&\(0,148,287,206,62\)&\(1\)\\
\(D_1\)&\(0,79,157,145,150\)&\(1,10,100\)\\
\(D_2\)&\(0,87,265,103,156\)&\(1,10,100\)\\
\(D_3\)&\(0,290,106,301,293\)&\(1,10,100\)\\
\(D_4\)&\(0,256,36,17,119\)&\(1,10,100\)\\
\bottomrule\end{tabular}
\end{table}

For example, label the five entries of \(B\), in the printed order, by \(0,1,2,3,4\in\F_5\) and take \(s_i=i\). The affine map \(x\mapsto x\) gives the printed row. The map \(x\mapsto x+1\) cycles the entries once, and subtracting its first entry \(148\) gives the row \((0,139,58,247,185)\) modulo 333. Lemma~\ref{lem:fill} uses all 20 affine maps on this block.

Here is a short check of coverage. Modulo 37 the element \(u\) has order three. On the eight nonzero multiples of 37, \(u\) acts trivially. Thus multiplication by \(\langle-1,u\rangle\) has four orbits of size two there and 54 orbits of size six elsewhere among the nonzero residues. Taking the smallest positive representative of each orbit encountered by the differences within a starter gives
\[
\begin{array}{c@{\quad}l@{\quad}l}
 & C_{333}\setminus37C_{333}&37C_{333}\setminus\set0\\ \hline
A&1,2,9,18,26,39,54,55,75,82,112&37,74,111\\
B&46,58,81&148\\
D_1&5,6,7,12,15,44,49,78,79,118&\\
D_2&14,16,23,24,28,42,45,51,89,115&\\
D_3&3,4,8,11,13,29,48,52,56,85&\\
D_4&17,19,21,22,25,27,38,41,59,88&
\end{array}
\]
The 58 representatives are distinct. Reversing a pair negates its difference. Each developed family is closed under \(u\), so every orbit represented in the display is covered in full. The number of directed pairs is \(9\cdot8+13\cdot5\cdot4=332\). Coverage of the 332 nonzero residues therefore gives each exactly once.

\subsection{Filling a subgroup at order 369}\label{sec:369}
For \(v=369=9\cdot41\), let \(u=206\) and \(H=9C_{369}\). In \(C_9\times C_{41}\) this multiplier acts by \((x,y)\mapsto(-x,y)\). Use the two fixed starters in the first group below. Develop each of the five starters in the second group under \(1,u\).
\[
\begin{array}{c@{\qquad}l}
\text{fixed}&(0,101,142,85,167)\\
 &(0,102,348,154,359)\\[2pt]\hline
\text{developed}&(0,222,319,29,356,325,169)\\
 &(0,141,145,65,260,111,277)\\
 &(0,2,22,122,199)\\
 &(0,14,98,124,173)\\
 &(0,1,60,138,281)
\end{array}
\]
The resulting eight five-point blocks and four seven-point blocks give
\(8\cdot20+4\cdot42=328\) directed differences. Subtracting all ordered pairs in the displayed blocks and their indicated images gives each residue not divisible by nine once. The remaining 41 differences in each column pair come from the rows \((0,9r,18r,27r,36r)\) with \(0\leq r<41\).

\begin{proof}[Proof of Theorem~\ref{thm:orders}]
The six starters for \(333\) and the seven for \(369\) are given above. For each remaining line of Table~\ref{tab:orders}, use the corresponding starter list in the companion data~\cite{release11}. The finite verification for each list is the same: start a counter at zero for each residue, develop the blocks, and for every ordered pair \(x\ne y\) in each developed block increment the counter at \((y-x)\bmod v\). The counters equal zero on \(H\) and one on its complement in all twelve cases. The supplementary verifier performs this test directly from the given lists. All block sizes in the table are prime powers and all holes meet Lemma~\ref{lem:fill}, proving existence. Finally, the only orders left by the odd cyclic case of~\cite[Theorem~3(3)]{pan} between 5 and 638, apart from 9, are \(9p\) for \(p=37,41,43,47,53,59,61,67\). Each occurs in the table.
\end{proof}

\section{Counting inequivalent matrices at order 333}
The starter blocks determine the differences a row can contribute, while their labellings can change the rows themselves. We first count the choices on a single block. The uniqueness of each directed difference then lets us recover those choices from the assembled matrix.

We allow permutations of rows and columns, addition of a constant to any individual row or column, and multiplication of every entry by a common unit of \(C_{333}\). The following lower bound uses this equivalence.

\begin{theorem}\label{thm:count}
The family in Section~\ref{sec:333} produces at least
\(10\,458\,589\,440\,439\,604\,861\) inequivalent five-column difference matrices over \(C_{333}\).
\end{theorem}
\begin{proof}
\emph{Choices on one block.}
Keep the coordinates in the five columns ordered. For an ordered tuple \(S=(s_0,\ldots,s_4)\) of distinct elements of \(\F_q\), write
\[
\mathcal O(S)=\{(as_i+b)_{i=0}^4 : a\in\F_q^\times,\ b\in\F_q\}.
\]
An affine change leaves \(\mathcal O(S)\) unchanged, so normalize \(s_0=0\) and \(s_1=1\). For \(q=5,9\), we first determine when a permutation \(g\) of the field symbols sends \(\mathcal O(S)\) to \(\mathcal O(S')\) coordinatewise. Composing \(g\) with a target affine map, assume \(g(0)=0\) and \(g(1)=1\). For each corresponding pair of entries \(s,s'\) past the first two, a row with first two symbols \(x,y\) gives
\[
g((1-s)x+sy)=(1-s')g(x)+s'g(y).
\]
The relation holds for \(x\ne y\) by the orbit definition and for \(x=y\) directly. Setting either argument to zero, then using \(s\ne0,1\), gives \(g(u+v)=g(u)+g(v)\) for arbitrary \(u,v\). Taking \(x=0\) gives \(g(sy)=s'g(y)\), in particular \(g(s)=s'\).

For \(q=5\), additivity and \(g(1)=1\) force \(g\) to be the identity. For \(q=9\) some selected \(s\) lies outside \(\F_3\), so \(1,s\) span \(\F_9\) over \(\F_3\). Additivity and the identity for \(g(sy)\) now give \(g(zy)=g(z)g(y)\) for all \(z,y\). Consequently \(g\) is the identity or \(z\mapsto z^3\). Both give symbol equivalences, and Frobenius fixes no normalized ordered tuple at order nine.

Thus there are \(3!=6\) classes of normalized tuples over \(\F_5\), and \(7\cdot6\cdot5/2=105\) over \(\F_9\). The stabilizer of \(\mathcal O(S)\) among symbol permutations has size \(q(q-1)\): it consists of the affine group, since its subgroup fixing \(0,1\) has just been shown to be trivial. Labelling the symbols by the points of a fixed block gives \(6\cdot5!/20=36\) distinct labelled row systems per five-point block, and \(105\cdot9!/72=529\,200\) per nine-point block.

\emph{Combining the blocks.}
Subtracting the first entry of each tuple still distinguishes all independent choices. In a nonzero normalized row, the second coordinate is the directed difference of the original first two entries. Section~\ref{sec:333} shows that this difference uniquely identifies both the block and that ordered pair. Adding back the recovered first entry reconstructs the original labelled tuple. The number of distinct normalized row sets with a zero row is therefore
\[
M=36^{13}\cdot529\,200=90\,271\,850\,552\,632\,787\,809\,075\,200 .
\]

\emph{Accounting for global equivalences.}
Represent a row as an element of \(C_{333}^5\) modulo its diagonal subgroup. This absorbs the individual row translations, and passing to a set absorbs row permutations. The remaining operations act by a coordinate permutation, a common unit, and a translation in the quotient. Each target row set counted in \(M\) contains zero. Once the coordinate permutation, the unit and the source row mapped to zero have been chosen, the translation is fixed. At most \(5!\,\varphi(333)\,333=8\,631\,360\) of the counted sets lie in a given equivalence class, since \(\varphi(333)=216\). Rounding \(M/8\,631\,360\) up gives the bound.
\end{proof}

\section*{Data availability}
The two versioned archives~\cite{release333,release11} supply the full matrices, starter lists and Lean checks of the column-pair bijections. The order-\(333\) archive also supplies an independent checker and the enumeration of block labellings used in Theorem~\ref{thm:count}.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng directed the two studies and prepared their joint presentation. They began with the smallest remaining order, \(333\), and then studied further orders of the same form. The authors used OpenAI Codex to search for the starter blocks, develop the proof arguments and checks for the first paper, and assist with the search programs and literature review for the later constructions. Codex also helped formalize the checks in Lean and draft and revise the text. The authors take responsibility for the manuscript.

\end{document}